\PassOptionsToPackage{unicode}{hyperref}
\PassOptionsToPackage{hyphens}{url}
\documentclass[
  11pt,
]{article}
\usepackage{amsmath,amssymb}
\usepackage{iftex}
\ifPDFTeX
  \usepackage[T1]{fontenc}
  \usepackage[utf8]{inputenc}
  \usepackage{textcomp} 
\else 
  \usepackage{unicode-math} 
  \defaultfontfeatures{Scale=MatchLowercase}
  \defaultfontfeatures[\rmfamily]{Ligatures=TeX,Scale=1}
\fi
\usepackage{lmodern}
\ifPDFTeX\else
\fi
\IfFileExists{upquote.sty}{\usepackage{upquote}}{}
\IfFileExists{microtype.sty}{
  \usepackage[]{microtype}
  \UseMicrotypeSet[protrusion]{basicmath} 
}{}
\makeatletter
\@ifundefined{KOMAClassName}{
  \IfFileExists{parskip.sty}{%
    \usepackage{parskip}
  }{
    \setlength{\parindent}{0pt}
    \setlength{\parskip}{6pt plus 2pt minus 1pt}}
}{
  \KOMAoptions{parskip=half}}
\makeatother
\usepackage{xcolor}
\usepackage[margin=1in]{geometry}
\providecommand{\tightlist}{%
  \setlength{\itemsep}{0pt}\setlength{\parskip}{0pt}}
\ifLuaTeX
  \usepackage{selnolig}  
\fi
\usepackage{bookmark}
\IfFileExists{xurl.sty}{\usepackage{xurl}}{} 
\hypersetup{
  pdftitle={Detectable scattering with small vacuum production, and a massless obstruction},
  hidelinks,
  pdfcreator={LaTeX via pandoc}}

\title{Detectable scattering with small vacuum production, and a
massless obstruction}
  \author{Lin Tao\\[2pt]\small Independent Researcher, Shanghai, China\\
    \small\href{mailto:teller.lin@outlook.com}{teller.lin@outlook.com}\enspace
    \href{https://orcid.org/0009-0004-1291-515X}{ORCID: 0009-0004-1291-515X}}
  \hypersetup{pdfauthor={Lin Tao}}
\date{}

\allowdisplaybreaks[2]
\begin{document}
\maketitle
\begin{abstract}
We study weak, slow potential pulses for two real Klein--Gordon fields
in four-dimensional Minkowski spacetime, with amplitude \(T^{-1}\) and
spacetime support of size \(T\). At fixed positive mass the entire
outgoing creation block is smaller than every power of \(T^{-1}\) in
each fixed energy-weighted Hilbert--Schmidt norm. Nevertheless a choice
of pulse gives a limiting relative phase of \(\pi\) for a normalized moving
one-particle packet, with an unconditional global readout tending to
unit contrast. The same suppression does not hold uniformly over
massless profiles: a fixed smooth nonnegative pulse with an interior
quadratic zero populates a strictly band-limited outgoing mode near
\(|p|=T^{-3/4}/2\) by an amount bounded away from zero. Integrating over packet centers gives a lower bound of order
\(T^{3/4}\) on the total mean number for this compact spatial pulse.
\end{abstract}
\noindent\textbf{Keywords:} Klein--Gordon scattering, particle creation,
Bogoliubov transformations, adiabatic limit, massless fields

\medskip
Perturbations confined to a bounded spacetime region cannot induce a
nontrivial relative scattering while exactly preserving the free vacuum
in the chosen Fock representation. The reason is elementary: the
implementer commutes with fields in the causal complement of the pulse support.
Indeed, free solutions sourced there by compact tests vanish on that
support by finite propagation and hence scatter trivially. The associated
Weyl operators therefore commute with the implementer. A
vacuum-preserving implementer then fixes a dense set, by vacuum
cyclicity for that complement. We use this only as an exact calibration,
not as an estimate of closeness to the vacuum or an originality claim
{[}9{]}.

Here the operation region is allowed to grow. This separates two
questions: whether the exact outgoing vacuum is altered, and how much it
is altered relative to a detectable action on an incoming particle. We
treat a fixed massive field and then exhibit a massless profile with
strictly positive infrared production. In the first part the trace
estimate is global in momentum and volume, and the contrast is a
projection on the full outgoing Fock space with no postselection. In the
second the global readout is a single strictly band-limited normalized
mode, not a local detector.

For comparison, the scalar cis-critical protocol of Das, Galante and
Myers [8] also touches zero quadratically. Its homogeneous mass squared
returns to a positive constant. Here the field is massless at both
ends, and we count all outgoing particles after an interaction of finite,
growing spatial extent. The distinction between endpoint particle numbers and
intermediate choices of basis is discussed in [4]. For fixed geometries
the smoothing comparison in [5] concerns regularity, whereas our
estimate tracks a Hilbert--Schmidt norm through dilation.

\section{Fixed positive mass}\label{fixed-positive-mass}

\textbf{Massive result.} Fix \(m>0\) and use the same free
representation for both real Klein--Gordon fields before and after the
pulse. For every fixed real \(f\in C_c^\infty(\mathbb R)\) and
\(W\in C_c^\infty(\mathbb R^3,\operatorname{Sym}_2\mathbb R)\), set, for
\(T\ge1\),

\[
V_T(t,x)=T^{-1} f(t/T)W(x/T),\qquad A=\sqrt{-\Delta+m^2}.
\]

The exact outgoing antilinear block obeys, for every fixed \(r\ge0\) and
every integer \(N\ge0\),

\[
\boxed{\ \|A^r\beta_T\|_{\mathrm{HS}}\le C_{r,N}T^{-N}.\ }
\tag{M.1}
\]

In particular, the \textbf{total} outgoing particle number and
normal-ordered free energy on vacuum input both decay faster than every
inverse power. For a fixed choice of profiles below, the relative
one-particle phase tends to \(\pi\) modulo \(2\pi\). A single bounded
output projection has probability zero under free propagation and at
least \(1-C/T\) with the pulse, with no conditioning on particle number.

The vacuum bound holds for all the profiles above. The signal is an
existence statement. Its value depends on transport along the chosen
ray. The example works for every fixed mass, with \(m=1\) and carrier
\(p_*=(1,0,0)\) as a concrete choice in natural units.

\subsection{Exact scattering in slow
time}\label{exact-scattering-in-slow-time}

Use \(\hbar=c=1\), \(s=t/T\), and a fixed interval \([a,b]\) with
\(\operatorname{supp}f\subset(a,b)\). Let \(U_V(t_2,t_1)\) propagate
Cauchy data for \(\ddot q+(A^2+V)q=0\). Compare free solutions at
reference time zero by

\[
S_T=U_0(0,Tb)U_{V_T}(Tb,Ta)U_0(Ta,0).
\]

The real data coordinate is \(z=(A^{1/2}q+iA^{-1/2}\dot q)/\sqrt2\) in
\(\mathfrak h=L^2(\mathbb R^3,\mathbb C^2)\). Write \(\mathcal C\) for
position-space conjugation. In this coordinate
\(S_Tz=\alpha_Tz+\beta_T\mathcal C z\). Reality and symmetry of \(V_T\)
give an invertible symplectic map by Cauchy uniqueness and conservation
of the symplectic form.

Use the doubled interaction coordinates
\((e^{itA}z,e^{-itA}\mathcal C z)\), and extend the two slots
independently by complexification. Put \(W_T=W(x/T)\) and
\(B_T=\tfrac12 A^{-1/2}W_T A^{-1/2}\). Differentiating the coordinates
gives the exact propagator \(Y_T\) with \(Y_T(a)=I\), \(Y_T'=G_TY_T\),
where for \(\sigma,\tau\in\{+1,-1\}\),

\[
G_{T,\sigma\tau}(s)
   =-i\sigma f(s)e^{i\sigma TsA} B_T e^{-i\tau TsA},
\qquad
Y_T(b)=
\begin{pmatrix}
\alpha_T&\beta_T\\
\mathcal C\beta_T\mathcal C&\mathcal C\alpha_T\mathcal C
\end{pmatrix}.
\tag{M.2}
\]

The factor \(T\) from changing time cancels exactly the strength
\(T^{-1}\). Since \(\|B_T\|\le\|W\|_\infty/(2m)\),

\[
\int_a^b\|G_T(s)\|\,ds\le m^{-1}\|W\|_\infty\|f\|_1=:M,\qquad
\sup_s\|Y_T(s)\|\le e^M .
\]

The time-ordered series thus converges in operator norm, uniformly in
\(T\). For each fixed \(T\), compact spatial support and local Rellich
compactness make \(B_T\) compact, so the blocks in (M.2) are norm
continuous. No uniform bound on the spatial volume is used.

\subsection{The full outgoing block}\label{the-full-outgoing-block}

\subsubsection{A derivative that preserves time
ordering}\label{a-derivative-that-preserves-time-ordering}

Use the unitary spatial Fourier transform with phase \(e^{-ip\cdot x}\)
in \textbf{both} slots. With \(\omega_p=\sqrt{|p|^2+m^2}\), define

\[
K_T(k)=(2\pi)^{-3/2}T^3\widehat W(Tk),\qquad
k_T(k)=\|K_T(k)\|_{\mathrm{op}}.
\]

The kernel of \(B_T\) is \(K_T(p-q)/(2\sqrt{\omega_p\omega_q})\).
Conjugation is already in the lower position-space slot. In a convention
using conjugated momentum amplitudes one reflects the input momentum,
leaving the norm estimates unchanged. Spatial scaling gives

\[
\|k_T\|_1=\|k_1\|_1,\qquad \|k_T\|_2=T^{3/2}\|k_1\|_2 .
\tag{M.3}
\]

Consider the order \(n\ge1\) contribution \(\beta_T^{(n)}\) to the upper
right block. Follow the vertices in increasing time order
\(s_1<\cdots<s_n\), with input \((\sigma_0,p_0)=(-1,q)\) and output
\((\sigma_n,p_n)=(+1,p)\). For each sequence of intermediate signs and
momenta, the time integral is

\[
I_n=\int_{s_1<\cdots<s_n}
  \exp\!\left(iT\sum_{j=1}^n s_j\Delta_j\right)
  \prod_{j=1}^n f(s_j)\,d^ns,\qquad
\Delta_j=\sigma_j\omega_{p_j}-\sigma_{j-1}\omega_{p_{j-1}} .
\]

The remaining factors are the time-independent matrix kernels of \(B_T\)
in chronological product order and scalars \(-i\sigma_j\). Intermediate
momenta are integrated over \(\mathbb R^3\). For fixed \(n\) the product
of absolute kernels is integrable against compactly supported smooth
momentum tests by \(\|k_T\|_1<\infty\) and \(\omega\ge m\). Thus time
integrations can be performed first.

A common translation of \textbf{all} vertex times has frequency

\[
\sum_j\Delta_j=\omega_p+\omega_q\ge 2m .
\tag{M.4}
\]

Individual differences can vanish. They never appear in denominators. To
integrate by parts take \(u=s_1\) and keep the gaps \(s_{j+1}-s_j>0\)
fixed. Then \(\partial_u=\sum_j\partial_{s_j}\), \(u\) runs over
\(\mathbb R\), and the amplitude is smooth and compactly supported in
\(u\). There are no endpoint terms and no terms on coincident-time
faces, even after repeated differentiation. Equivalently the common
derivative annihilates the ordering indicator distributionally.

Let \(L=b-a\) and \(F_k=\max(1,\max_{0\le j\le k}\|f^{(j)}\|_\infty)\).
Taking \(k\) common derivatives gives at most \(n^k\) terms counted with
multiplicities. They are supported in the ordered part of \([a,b]^n\),
of volume \(L^n/n!\). Thus

\[
|I_n|\le
  \frac{n^k(LF_k)^n}{n!\,T^k(\omega_p+\omega_q)^k}.
\tag{M.5}
\]

This cancellation uses the completed scattering interval. A cut through
the pulse would introduce a moving boundary in the common-time variable.

\subsubsection{Volume, high momentum and the infinite
sum}\label{volume-high-momentum-and-the-infinite-sum}

Each kernel factor costs at most \(k_T(p_j-p_{j-1})/(2m)\) and there are
\(2^{n-1}\) sign paths. Submultiplicativity, (M.5) and integration over
the intermediate momenta yield

\[
\|\beta_T^{(n)}(p,q)\|_{\mathrm{op}}
 \le \frac{n^k(LF_k/m)^n}{n!\,T^k}
      \frac{k_T^{*n}(p-q)}{(\omega_p+\omega_q)^k},
\tag{M.6}
\]

where \(*n\) denotes \(n\)-fold convolution. This bound keeps the matrix
ordering and does not require the values of \(W\) to commute.

Choose an integer \(k>r+3/2\). For any scalar kernel profile \(H\) one
has

\[
\int dp\,dq\,
 \frac{\omega_p^{2r}|H(p-q)|^2}{(\omega_p+\omega_q)^{2k}}
 \le \|H\|_2^2\int_{\mathbb R^3}\omega_p^{-2(k-r)}\,dp <\infty
\quad(H\in L^2).
\]

Here \(m>0\) controls the low momenta. The exponent controls the entire
ultraviolet tail. Young's inequality gives
\(\|k_T^{*n}\|_2\le T^{3/2}\|k_1\|_2\|k_1\|_1^{n-1}\). Hence, including
the fixed factor that converts the matrix operator norm to the Frobenius
norm,

\[
\sum_{n\ge1}\|A^r\beta_T^{(n)}\|_{\mathrm{HS}}
 \le C_{m,r,k,W}\, T^{3/2-k}
       \sum_{n\ge1}\frac{n^k D_k^n}{n!}
 \le C'_{m,r,k,f,W}T^{3/2-k},
\tag{M.7}
\]

where \(D_k=(LF_k/m)\max(1,\|k_1\|_1)\). The factorial controls every
fixed number of derivatives. Only \textbf{one} spatial \(L^2\) factor
survives across all orders.

The sum is the weighted exact block. Indeed, applying the bounded
\(A^{-r}\) to the Hilbert--Schmidt limit gives the operator-norm sum in
(M.2), so the range and weight are justified even for unbounded \(A^r\).
Taking \(k\) arbitrarily large proves (M.1). This accounts
simultaneously for the growing volume, the soft region and the long
duration.

\subsection{What the vacuum bound means in Fock
space}\label{what-the-vacuum-bound-means-in-fock-space}

Use Weyl displacements \(\mathcal W(h)=\exp(a^\dagger(h)-a(h))\), with
\(a(h)\) antilinear. By Shale's criterion {[}3, Thm. A.2{]} there is an
implementer \(\mathcal U_T\) such that

\[
\mathcal U_T\mathcal W(h)\mathcal U_T^*=\mathcal W(S_T h).
\]

This convention carries an incoming displacement \(h\) to the outgoing
displacement \(S_T h\). Set \(\Phi_T=\mathcal U_T\Omega\). The inverse
symplectic map has blocks \((\alpha_T^*,-\beta_T^{\mathsf t})\) with
\(\beta_T^{\mathsf t}=\mathcal C\beta_T^*\mathcal C\). Differentiating
the inverse Weyl transformation on \(\Omega\) in the directions \(h,ih\)
gives
\(\mathcal U_T^*a(h)\Phi_T=a^\dagger(\beta_T^{\mathsf t}\mathcal C h)\Omega\).
The derivatives exist because the right-hand Weyl displacements act on
the vacuum. Consequently \(\|a(h)\Phi_T\|^2=\|\beta_T^*h\|^2\). Thus the
outgoing vacuum-input one-body density is \(\beta_T\beta_T^*\). With
\(\mathcal N=d\Gamma(I)\) and \(H_0=d\Gamma(A)\),

\[
\langle\mathcal N\rangle_{\Phi_T}=\|\beta_T\|_{\mathrm{HS}}^2,\qquad
\langle H_0\rangle_{\Phi_T}=\|A^{1/2}\beta_T\|_{\mathrm{HS}}^2 .
\tag{M.8}
\]

These follow by a basis sum, using monotone spectral truncation for the
energy. Both are \(O(T^{-N})\) for every \(N\). They count all outgoing
modes of both fields after switch-off, with no division by volume. In
what follows \(O(T^{-\infty})\) denotes such bounds for every power,
with separate constants.

\subsection{Positive-frequency transport for a normalized
packet}\label{positive-frequency-transport-for-a-normalized-packet}

\subsubsection{Effect of excursions to the opposite
sign}\label{effect-of-excursions-to-the-opposite-sign}

The endpoint bound alone would not control a phase accumulated through
virtual transitions. Split \(G_T=G_{\mathrm{d}}+G_{\mathrm{o}}\) into
its diagonal and off-diagonal frequency blocks. Let \(D_T(s,u)\) be the
unitary propagator of \(G_{\mathrm{d}}\). For
\(R_T(s)=\int_a^s G_{\mathrm{o}}(u)\,du\),

\[
\sup_{s\in[a,b]}\|R_T(s)\|\le C/T.
\tag{M.9}
\]

Indeed, for either off-diagonal kernel the scalar time integral is
bounded by \((\|f\|_\infty+\|f'\|_1)/(T(\omega_p+\omega_q))\) by one
integration by parts including the upper endpoint. Use \(2m\) in the
denominator, the \(1/(2m)\) kernel bound and the \(L^1\) convolution
estimate in (M.3). This is an operator-norm estimate for partial
evolutions.

The exact difference is
\(Y_T(s)-D_T(s,a)=\int_a^s D_T(s,u)R_T'(u)Y_T(u)\,du\). Integrating by
parts gives the endpoint \(R_T(s)Y_T(s)\) and the integral of
\(D_T(s,u)(G_{\mathrm{d}}(u)R_T(u)-R_T(u)G_T(u))Y_T(u)\). Equation (M.9)
and the integrable bound in the first subsection of the massive part
imply

\[
\sup_{s\in[a,b]}\|Y_T(s)-D_T(s,a)\|\le C/T .
\tag{M.10}
\]

Thus all excursions together change the leading positive-frequency
transport by at most \(O(T^{-1})\). No superpolynomial claim at
intermediate times is needed.

\subsubsection{Packet and limiting internal
evolution}\label{packet-and-limiting-internal-evolution}

Fix \(p_*=m(1,0,0)\), \(\omega_*=\sqrt2\,m\) and \(v_*=p_*/\omega_*\).
Define \(\rho(u)=e^{-1/u}\) for \(u>0\) and zero otherwise. Let
\(h(k)=c_h\rho(1-|k|^2)\) with \(c_h^{-2}=\int\rho(1-|k|^2)^2\,dk\) and
\(c_h>0\). The scalar packet at the free reference time is

\[
\widehat\psi_T(p)=\delta_T^{-3/2}h((p-p_*)/\delta_T),
\qquad \delta_T=\tfrac12\sqrt{m/T}.
\tag{M.11}
\]

It has norm one by change of variables, mean momentum \(p_*\) and a
momentum band bounded away from zero for \(mT\ge1\). Its center at
reference time is the origin. The physical incoming free coordinate at
\(Ta\) is \(e^{-iTaA}\psi_T c\) for the same unit internal vector \(c\)
in both experiments.

Write \(P=-i\nabla\). Plancherel gives
\(\|x\psi_T\|_2=O(\delta_T^{-1})\) and
\(\|(P-p_*)\psi_T\|_2=O(\delta_T)\). The Fourier identity
\(e^{itA}xe^{-itA}=x+tP/A\) and Lipschitz continuity of \(p/\omega_p\)
give uniformly for \(s\in[a,b]\),

\[
\|(x/T-sv_*)e^{-iTsA}\psi_T\|_2
 \le T^{-1}\|x\psi_T\|_2
       +|s|\,\|(P/A-v_*)\psi_T\|_2
 = O(T^{-1/2}).
\tag{M.12}
\]

Thus the freely propagated packet samples \(W(x/T)\) within
\(O(T^{-1/2})\) in norm of \(W(sv_*)\), by the bounded gradient of
\(W\). Also \(\|(A^{-1/2}-\omega_*^{-1/2})\psi_T\|_2=O(T^{-1/2})\). In
\(B_T\) first replace the right factor \(A^{-1/2}\) on the free packet,
then replace \(W_T\) by \(W(sv_*)\), and finally replace the left factor
on the resulting constant-matrix multiple of that packet. All remaining
factors are bounded. This proves, uniformly for unit \(c\),

\[
e^{iTsA}B_Te^{-iTsA}(\psi_T c)
   =\psi_T\,\frac{W(sv_*)}{2\omega_*}c
       +O_{\mathfrak h}(T^{-1/2}).
\]

Let \(Z(a)=I_2\) and solve the finite-dimensional unitary equation

\[
iZ'(s)=\frac{f(s)}{2\omega_*}W(sv_*) Z(s).
\tag{M.13}
\]

Inserting \(\psi_T Z(s)c\) into the positive diagonal evolution leaves a
residual bounded by \(C|f(s)|T^{-1/2}\). Duhamel with that unitary
evolution, followed by (M.10), gives

\[
\boxed{\quad \alpha_T(\psi_T c)=\psi_T Z(b)c+O_{\mathfrak h}(T^{-1/2}).\quad}
\tag{M.14}
\]

Equation (M.13) also states the profile dependence if the matrices along
the ray do not commute. The time ordering in it is essential in that
case.

\subsection{\texorpdfstring{A relative phase of \(\pi\) and an
unconditional
measurement}{A relative phase of \textbackslash pi and an unconditional measurement}}\label{a-relative-phase-of-pi-and-an-unconditional-measurement}

Use \([a,b]=[-2,2]\) and fix, once for all \(T\),

\[
f(s)=\frac{\rho(1-s^2)}{\int_{\mathbb R}\rho(1-u^2)\,du},
\qquad
\chi(y)=\frac{\rho(4-|y|^2)}{\rho(4-|y|^2)+\rho(|y|^2-1)},
\qquad
W(y)=\pi\omega_*\,\chi(y)
        \begin{pmatrix}1&0\\0&-1\end{pmatrix}.
\tag{M.15}
\]

These profiles are real and smooth, with \(\chi=1\) on the unit ball and
zero outside radius two. For \(f(s)\ne0\), \(|sv_*|<1\). The
instantaneous squared mass is positive for all sufficiently large \(T\)
since \(\|V_T\|_\infty=O(T^{-1})\). Equation (M.13) gives

\[
Z(b)=\operatorname{diag}(e^{-i\pi/2},e^{i\pi/2}),\qquad
c_\pm=2^{-1/2}(1,\pm1)^{\mathsf t},\qquad
Z(b)c_+=-i c_- .
\]

Take the same input
\(|\mathrm{in}_T\rangle=a^\dagger(\psi_T c_+)\Omega\) with and without
the pulse. It remains to control the physical output in the full Fock
norm.

Choose the harmless overall phase of \(\mathcal U_T\) so
\(\langle\Omega,\Phi_T\rangle\ge0\). With
\(\epsilon_T=\|\beta_T\|_{\mathrm{HS}}\), (M.8) gives
\(\|\Phi_T-\Omega\|^2\le 2\epsilon_T^2\) and
\(\|\mathcal N^{1/2}(\Phi_T-\Omega)\|=\epsilon_T\). Differentiating the
Weyl relations in directions \(h\) and \(ih\) gives

\[
\mathcal U_T a^\dagger(h)\Omega
 =\big(a^\dagger(\alpha_T h)-a(\beta_T\mathcal C h)\big)\Phi_T .
\]

The derivatives act on \(\Omega\) and \(\Phi_T\), which lie in the form
domain of \(\mathcal N\) by (M.8). The creation and annihilation bounds
with \((\mathcal N+1)^{1/2}\) and \(\mathcal N^{1/2}\) therefore give,
uniformly for \(\|h\|=1\),

\[
\|\mathcal U_T a^\dagger(h)\Omega-a^\dagger(\alpha_T h)\Omega\|
 \le \sqrt3\,\|\alpha_T\|\epsilon_T+\|\beta_T\|\epsilon_T
 =O(T^{-\infty}).
\tag{M.16}
\]

In particular all leakage out of the one-particle sector is covered.
Using (M.14),

\[
\|\mathcal U_T|\mathrm{in}_T\rangle
        +i\,a^\dagger(\psi_T c_-)\Omega\|=O(T^{-1/2}).
\]

Measure the projection \(\Pi_-\) equal to
\(I_{L^2}\otimes |c_-\rangle\langle c_-|\) on the one-particle sector
and zero elsewhere. This is the event ``exactly one particle, in the
difference channel'' after a fixed real orthogonal mixing of the two
equal-mass fields. It neither resolves a plane wave nor requires a
vacuum-to-one-particle phase reference. All other outcomes count as
failure. The target vector lies in its range, so squaring the norm of
the orthogonal complement yields

\[
\boxed{\quad P_{\mathrm{free}}(\Pi_-)=0,\qquad
 P_{\mathrm{pulse}}(\Pi_-)\ge 1-C/T .\quad}
\tag{M.17}
\]

Equivalently, the outgoing amplitudes in the two original packet modes,
after removing the common phase, are \((-i,i)/\sqrt2+O(T^{-1/2})\).
Their ratio tends to \(-1\) while the free ratio is \(+1\). Neither the
factor \(-i\) nor the overall phase convention of the implementer
affects (M.17). The common free propagation to the detection time
commutes with this channel projection.

\section{Zero mass}\label{zero-mass}

\textbf{Massless counterexample.} There is a single fixed pair of
smooth, nonnegative, compactly supported profiles in the prescribed
family \(V_T(t,x)=T^{-1}f(t/T)W(x/T)\) and a normalized outgoing
one-particle mode \(g_T\) for which

\[
\boxed{\displaystyle
\liminf_{T\to\infty}\|\beta_T\|_{\mathrm{HS}}^2
\ \ge\ \liminf_{T\to\infty}\|\beta_T^*g_T\|^2
\ \ge\ \frac{n_*^2}{1+2n_*}>0,\qquad n_*=e^{-\pi/4}.}
\tag{Z.1}
\]

In fact, for the same profiles and some \(c>0\), we will show that
\(\|\beta_T\|_{\mathrm{HS}}^2\ge cT^{3/4}\) for all sufficiently large \(T\).

The middle quantity in (Z.1) is the mean occupation of \textbf{one} output mode
on vacuum input. The left side concerns the total number in both fields.
For all sufficiently large \(T\) the mode has strict momentum support in

\[
\left|T^{3/4}|p|-\tfrac12\right|\le T^{-1/8}.
\tag{Z.2}
\]

The bound holds along the full large-\(T\) limit. The mechanism is an
interior quadratic zero of the nonnegative squared-mass pulse. The
smooth switch-on and switch-off produce vanishing additional mixing on
the band used here. No squared frequency becomes negative.

\subsection{Fixed profiles and the massless
normalization}\label{fixed-profiles-and-the-massless-normalization}

Work in fixed units with propagation speed one. Define
\(\rho(v)=e^{-1/v}\) for \(v>0\) and zero otherwise. Take

\[
\begin{aligned}
\eta(s)&=\frac{\rho(2-|s|)}{\rho(2-|s|)+\rho(|s|-1)},&
b(s)&=s\eta(s),& f(s)&=b(s)^2,\\
\chi(y)&=\frac{\rho(7-|y|)}{\rho(7-|y|)+\rho(|y|-6)},&
W(y)&=\chi(y)I_2 .
\end{aligned}
\tag{Z.3}
\]

The cutoffs are constant near their origins. Thus \(f=s^2\) for
\(|s|\le1\), \(f=0\) for \(|s|\ge2\), and \(\chi=1\) on the ball of
radius six and zero outside radius seven. The support grows only through
the displayed dilation. The operator \(-\Delta+V_T(t,\cdot)\) is
nonnegative at every time. We use just the first field for the test.

For free real data \((q,\dot q)\) let \(A=|D|=\sqrt{-\Delta}\) and

\[
z(q,\dot q)=\frac{A^{1/2}q+iA^{-1/2}\dot q}{\sqrt2}
\in \mathfrak h=L^2(\mathbb R^3;\mathbb C^2).
\]

Use the unitary Fourier transform and the homogeneous data completion
\(\dot H^{1/2}\oplus\dot H^{-1/2}\). For real data, \(2\|z\|^2\) is the
sum of the squared homogeneous norms. We use \(|D|^{-1/2}\) as a
homogeneous Fourier multiplier. The singular weight \(1/|p|\) for the
velocity is locally integrable in three dimensions. No spatially
constant oscillator is included.

Set \(s=t/T\), \(y=x/T\), \(Q(s,y)=Tq(Ts,Ty)\) and \(P=\partial_s Q\).
With \(L=T^{1/4}\) the \textbf{exact} scaled equation is

\[
Q_{ss}-\Delta_y Q+L^4 f(s)\chi(y)Q=0 .
\tag{Z.4}
\]

The data coordinate scales by the unitary
\(\mathcal D_T h(y)=T^{3/2}h(Ty)\), because \(P=T^2\dot q(Ts,Ty)\). In
particular \(\xi=Tp\) is the scaled momentum. The coefficient \(L^4=T\)
in (Z.4) comes from the two derivatives and the original strength
\(T^{-1}\).

Let \(F_T\) be forward propagation of (Z.4) from \(s=-2\) to \(s=2\) in
the \(z\) coordinate. With free reference time zero the physical
relative scattering map is

\[
S_T=e^{2iTA}\mathcal D_T^{-1} F_T\mathcal D_T e^{2iTA}
    =\alpha_T+\beta_T\mathcal C ,
\tag{Z.5}
\]

where \(\mathcal C\) is position-space conjugation. A final scaled unit
vector \(h\) gives the outgoing free label
\(g=e^{2iTA}\mathcal D_T^{-1}h\). Hence \(\|S_T^{-1}g\|=\|F_T^{-1}h\|\).
The free unitary factors in (Z.5) change no momentum support.

\subsubsection{Why backward amplification
suffices}\label{why-backward-amplification-suffices}

For a symplectic map in (Z.5),
\(S_T^{-1}g=\alpha_T^*g-\mathcal C\beta_T^*g\) and
\(\|\alpha_T^*g\|^2-\|\beta_T^*g\|^2=1\) for unit \(g\). Thus, writing
\(x=\|\beta_T^*g\|\),

\[
\|S_T^{-1}g\|\le\sqrt{1+x^2}+x,\qquad
\|S_T^{-1}g\|\ge d>1\ \Longrightarrow\
 x^2\ge \tfrac14(d-d^{-1})^2 .
\tag{Z.6}
\]

The final massless subsection verifies implementability and the number
formula at zero mass. The advantage of (Z.6) is that only one pair of
real, compactly supported final data needs to be propagated through the
spatial plateau. Applying a positive-frequency projector to local data
before using finite propagation could destroy the support argument.

\subsection{Exact transfer on the
plateau}\label{exact-transfer-on-the-plateau}

As an auxiliary Cauchy calculation set \(\chi=1\) in (Z.4). For
\(r=|\xi|>0\) a Fourier mode obeys

\[
w''(s)+\Omega(s)^2w(s)=0,\qquad
\Omega(s)^2=r^2+L^4 b(s)^2 .
\tag{Z.7}
\]

Denote its positive-to-negative frequency coefficient between \(-2\) and
\(2\) by \(B_L(r)\), using the endpoint frequency \(r\) and unit
Wronskian normalization. We will prove

\[
|B_L(L\kappa)|^2=e^{-\pi\kappa^2}+o(1)
\quad\text{uniformly for }\ \tfrac14\le\kappa\le\tfrac34 .
\tag{Z.8}
\]

This calculation uses scalar transfer matrices only. No particle number
or unitary implementer for an infinite homogeneous field is used.

\subsubsection{The interior zero}\label{the-interior-zero}

On \([-1,1]\) put \(u=Ls\) and \(r=L\kappa\). The exact equation in
\(u\) is

\[
v''(u)+(u^2+\kappa^2)v(u)=0,\qquad |u|\le L.
\tag{Z.9}
\]

For matching, use the solutions of this same Weber equation on the line.
The corresponding parabolic scattering coefficient is familiar from
{[}6, Eqs. (50), (54)--(55){]}. We check its normalization and the
finite endpoints explicitly.

Let \(a=i\kappa^2/2\), \(z_u=\sqrt2\,e^{i\pi/4}u\) and take

\[
v_+(u)=2^{-1/4}e^{-\pi\kappa^2/8}U(a,z_u),
\qquad v_{\mathrm{in}}(u)=\overline{v_+(-u)}.
\]

Here \(U_{zz}=(z^2/4+a)U\) {[}7{]}. As \(u\to+\infty\),

\[
\begin{aligned}
v_+(u)&=(2u)^{-1/2}\exp\!\left(-i\left[
  u^2/2+(\kappa^2/2)\log(\sqrt2 u)+\pi/8\right]\right)
       (1+O(u^{-2})),\\
v_+'(u)&=-iu\,v_+(u)+O(u^{-3/2}).
\end{aligned}
\tag{Z.10}
\]

For uniformity, use {[}7, Eq. (12.5.1){]}

\[
U(a,z)=\frac{e^{-z^2/4}}{\Gamma(a+1/2)}
 \int_0^\infty t^{a-1/2}e^{-zt-t^2/2}\,dt .
\]

At \(z=z_u\) the real part is \(u\). Replacing \(e^{-t^2/2}\) by one
gives the leading Laplace integral, with absolute error \(O(u^{-5/2})\)
since \(|1-e^{-t^2/2}|\le t^2/2\). Differentiating the integral
contributes \(O(u^{-3/2})\). The constants are uniform on the stated
\(\kappa\) interval.

With \(\mathcal W(v,w)=vw'-v'w\), (Z.10) gives
\(\mathcal W(v_+,\overline{v_+})=i\). The values at zero from {[}7, Eqs.
(12.2.6)--(12.2.7){]} and gamma reflection give, for
\(d=\pi\kappa^2/4\),

\[
\begin{aligned}
\overline{v_+(0)}\,v_+'(0)
 &= -\frac{\pi e^{-d}e^{i\pi/4}}
 {\Gamma(3/4-a/2)\Gamma(1/4+a/2)}\\
 &= -e^{-d}e^{i\pi/4}\sin(\pi/4+id)
 =-\tfrac12(e^{-2d}+i).
\end{aligned}
\]

It follows that
\(\mathcal W(v_+,v_{\mathrm{in}})=-2\operatorname{Re}(\overline{v_+(0)}v_+'(0))=e^{-2d}\).
In the expansion \(v_{\mathrm{in}}=A_c v_++B_c\overline{v_+}\) this
gives \(B_c=-i e^{-\pi\kappa^2/2}\) and \(|A_c|^2=1+|B_c|^2\). Both
coefficients are uniformly bounded.

To return to the finite interval, use \(L^{-1/2}v(Ls)\) to preserve the
Wronskian in \(s\). Measure endpoint data in coordinates
\((\sqrt\Omega\,w,w'/\sqrt\Omega)\). At \(s=1\) the column for \(v_+\)
is a unit phase times \((1,-i)^{\mathsf t}/\sqrt2\) up to \(O(L^{-2})\),
by (Z.10) and \(\sqrt{L^2+\kappa^2}/L=1+O(L^{-2})\). The same holds at
\(-1\) for \(v_{\mathrm{in}}\). Conjugates give the other columns. These
bases have uniformly bounded inverses. The exact central transfer
therefore has the above connection matrix up to diagonal unit phases and
a uniform \(O(L^{-2})\) error.

\subsubsection{Control of both smooth switching
regions}\label{control-of-both-smooth-switching-regions}

On \(1\le s\le2\) put \(\delta=\kappa/L\), \(D=(b^2+\delta^2)^{1/2}\),
so \(\Omega=L^2D\). Use the two comparison columns formed by
\(w_0=(2\Omega)^{-1/2}\exp(-i\int_1^s\Omega)\) and its conjugate,
together with their derivatives. Their determinant is \(i\), and

\[
w_0''+\Omega^2 w_0=Ew_0,\qquad
E=\tfrac34(\Omega'/\Omega)^2-\tfrac12\Omega''/\Omega .
\]

Express an exact solution and its derivative in this moving basis. If
\(J\) is the matrix of comparison columns, the coefficient generator is
\(-J^{-1}(0,1)^{\mathsf t}(Ew_0,E\overline{w_0})\). Its norm is at most
\(C|E|/\Omega\) because both the second column of \(J^{-1}\) and the
first row of \(J\) have norm \(\Omega^{-1/2}\). Thus the coefficient
transfer differs from identity by at most \(\exp(C\int |E|/\Omega)-1\).
Using \(|D'|\le |b'|\) and \(D''=\delta^2(b')^2/D^3+bb''/D\) gives

\[
\int_1^2\frac{|E|}{\Omega}\,ds
 \le C L^{-2}\int_1^2
 \left(\frac{|b'|^2}{D^3}+\frac{|b''|}{D^2}\right)ds=o(1).
\tag{Z.11}
\]

For the second term, \(L^{-2}D^{-2}\le16\) and it tends to zero at every
\(s<2\). For the first, away from \(2\) there is a strictly positive
minimum of \(b\). Near \(2\), \(b\) decreases to zero with
\(b'(2)=0\). Indeed, on \((1,2)\) one has
\(\eta'=-\eta(1-\eta)((2-s)^{-2}+(s-1)^{-2})\). Given any
\(\varepsilon>0\), take a terminal interval where \(|b'|\le\varepsilon\)
and \(b\) is monotone. Its first term is bounded by

\[
\varepsilon L^{-2}\int_0^\infty \frac{dv}{(v^2+\delta^2)^{3/2}}
  =\varepsilon/\kappa^2\le16\varepsilon .
\]

These estimates are uniform. At \(s=2\) the columns are exact frequency
columns up to phases, since \(\Omega'=0\). At \(s=1\) their normalized
derivative correction is \(O(|\Omega'|/\Omega^2)=O(L^{-2})\). The
reflected interval has the same bounds by evenness of \(f\). In the
frequency basis each outer transfer is therefore a diagonal phase matrix
plus \(o(1)\). Composing with the uniformly bounded central transfer
proves (Z.8). The potentially large accumulated phases cannot cancel the
single order-one conversion.

\subsection{From a scalar transfer to compact final
data}\label{from-a-scalar-transfer-to-compact-final-data}

Let \(M_L(r)\) be the \textbf{backward} transfer of (Z.7) from \(2\) to
\(-2\) in real coordinates \((\sqrt r\,w,w'/\sqrt r)\). It is a real
determinant-one matrix. The unitary change of coordinates to
\((X+iY,X-iY)/\sqrt2\) sends the forward matrix to a Bogoliubov matrix
with squared entry moduli \(1+|B_L|^2\) on the diagonal and \(|B_L|^2\)
off it. Inversion preserves their sum. Hence

\[
\operatorname{tr}(M_L^{\mathsf t}M_L)=2+4|B_L(r)|^2 .
\tag{Z.12}
\]

A single packet will test both columns of this matrix. Using just a
field displacement could miss the expanding direction for some phases.

Take a fixed real \(\varphi\in C_c^\infty(B_1)\) of \(L^2\) norm one,
for instance the normalized bump \(\rho(1-4|y|^2)\). Set \(K=L/2\) and
at \(s=2\) take real data in field one,

\[
Q_L(y)=\varphi(y)\cos(Ky_1),\qquad P_L(y)=-\partial_{y_1}Q_L(y).
\tag{Z.13}
\]

Field two has zero data. Their backward propagation under (Z.7) is
supported at time \(s\) in the ball of radius \(1+2-s\le5\), by finite
speed for a wave operator with a smooth lower-order term. The entire
solution therefore solves (Z.4) on \([-2,2]\), since \(\chi=1\) on the
larger ball of radius six. Uniqueness gives equality of the
\textbf{whole} backward Cauchy data, including their values outside the
initial support. This is the only use of the homogeneous auxiliary
equation.

For \(r=|\xi|\), let \(Z_L=z(Q_L,P_L)\) and \(d_L=\|Z_L\|\). In the
active field,

\[
\widehat Z_L(\xi)=\frac{r+\xi_1}{\sqrt{2r}}\,\widehat Q_L(\xi),
\qquad
d_L^2=\tfrac12\int (r+\xi_1^2/r)|\widehat Q_L|^2\,d\xi .
\tag{Z.14}
\]

The odd term integrates to zero. All weights here are bounded by a
constant times \(r\) near zero. The two input coordinates of the real
transfer are \(\sqrt r\,\widehat Q_L\) and
\(-i\xi_1\widehat Q_L/\sqrt r\). Their cross term has zero real part
pointwise. Thus for any band \(\mathcal B\) the reality of \(M_L\),
positivity outside the band, and (Z.12) imply

\[
\begin{aligned}
\|F_T^{-1}Z_L\|^2
 &=\tfrac12\int |\widehat Q_L|^2
 \left(r\,|M_L e_1|^2+\frac{\xi_1^2}{r}|M_L e_2|^2\right)d\xi\\
 &\ge\int_{\mathcal B}\frac{\xi_1^2}{r}
       (1+2|B_L(r)|^2)|\widehat Q_L|^2\,d\xi .
\end{aligned}
\tag{Z.15}
\]

Here \(e_1,e_2\) label the two real Cauchy coordinates. In the
inequality we used \(\xi_1^2/r\le r\). The norm equality uses the
integrated real-data norm also at the early time. No pointwise
cancellation of the complex \(z\) cross term at that time is needed.

Use the shell \(\mathcal B_L=\{\xi:||\xi|-K|\le L^{1/2}\}\). With
\(H=\widehat\varphi\),
\(\widehat Q_L=(H(\xi-K\mathbf e_1)+H(\xi+K\mathbf e_1))/2\), where
\(\mathbf e_1\) is the first spatial unit vector. We have

\[
\frac{d_L^2}{K}\longrightarrow \frac12,\qquad
\frac1K\int_{\mathcal B_L}\frac{\xi_1^2}{r}|\widehat Q_L|^2\,d\xi
       \longrightarrow\frac12 .
\tag{Z.16}
\]

Indeed, after translating either peak, \(r/K\) and \(\xi_1^2/(rK)\) both
tend to one and are dominated by \(1+|\zeta|\) for translated variable
\(\zeta\) and \(K\ge1\). Each weighted diagonal term contributes \(1/4\)
and the cross term vanishes by Schwartz decay. Off the shell each
translated argument has length at least \(L^{1/2}\), so the omitted
weighted tails decay faster than every power of \(L\).

On this shell \(\kappa=r/L=1/2+O(L^{-1/2})\). Equations (Z.8), (Z.15)
and (Z.16) give

\[
\liminf_{T\to\infty}
  \|F_T^{-1}(Z_L/d_L)\|^2\ge 1+2n_* .
\tag{Z.17}
\]

This already gives a normalized test with soft momentum concentration.
The next step removes its tails in the true spatially varying dynamics.

\subsection{A strictly band-limited outgoing
mode}\label{a-strictly-band-limited-outgoing-mode}

To control the cutoff error it suffices to have a polynomial bound on
the actual transfer. For (Z.4) use the auxiliary energy

\[
\mathcal E(s)=\|\nabla Q\|_2^2+\|P\|_2^2+
 (1+Tf(s))\|\chi^{1/2}Q\|_2^2 .
\]

The added term with coefficient one is only part of the estimate.
Differentiation using (Z.4) leaves
\(2\operatorname{Re}\langle\chi Q,P\rangle+Tf'(s)\|\chi^{1/2}Q\|_2^2\).
Consequently

\[
|\mathcal E'|\le\left(1+\frac{T|f'|}{1+Tf}\right)\mathcal E .
\]

The integral of the fraction is the total variation of \(\log(1+Tf)\),
which is \(O(\log(2+T))\). Indeed \(f\) has finitely many monotonicity
intervals. On \((1,2)\) the derivative of \(b\) is real analytic,
positive near \(1\) and negative near \(2\) by the formula in the
switching estimate above, so its zeros lie in a compact interior
interval and are finite. The remaining pieces follow from (Z.3).

At the free endpoints the energy is uniformly equivalent to the squared
\(\dot H^1\oplus L^2\) norm by
\(\|\chi^{1/2}Q\|_2\le\|\chi^{1/2}\|_3\|Q\|_6\le C\|\nabla Q\|_2\).
Grönwall in both directions gives polynomial bounds on this space. The
symplectic pairing \(\int(Q\cdot\widetilde P-P\cdot\widetilde Q)\,dy\)
between two data pairs identifies its dual with
\(L^2\oplus\dot H^{-1}\). Conservation transfers the inverse bound to
the forward dual bound and conversely. Interpolating these weighted
Fourier \(L^2\) spaces at \(1/2\) gives the required estimate on
\(\dot H^{1/2}\oplus\dot H^{-1/2}\),

\[
\|F_T\|+\|F_T^{-1}\|\le C(1+T)^C .
\tag{Z.18}
\]

These identities first hold on smooth compact data and extend by
density. In particular no inhomogeneous low-frequency norm was
substituted for the one-particle norm.

Now take the Fourier projection \(P_{\mathcal B_L}\) and define, for
large \(T\),

\[
h_L=\frac{P_{\mathcal B_L}Z_L}{\|P_{\mathcal B_L}Z_L\|},\qquad
g_T=e^{2iTA}\mathcal D_T^{-1}h_L .
\tag{Z.19}
\]

The denominator is nonzero by (Z.14)--(Z.16), and \(\|g_T\|=1\). The
shell rescales to (Z.2). Equation (Z.14) and the Schwartz tails give
\(\|h_L-Z_L/d_L\|=O(L^{-j})\) for every \(j\). Since \(T=L^4\), (Z.18)
sends this difference to \(o(1)\) under the true backward map. Finite
propagation was applied \textbf{before} this cutoff. Equations (Z.5) and
(Z.17) now give \(\liminf\|S_T^{-1}g_T\|^2\ge1+2n_*\). Applying (Z.6)
and taking \(d\uparrow\sqrt{1+2n_*}\) proves the mode bound in (Z.1).

\subsection{A growing lower bound for the total number}

The single-mode argument can be integrated over a family of packets.
One must control their overlap before counting their contributions.
In scaled momentum let
\[
  D_L=\{\lambda\in\mathbb R^3:2L/5\le|\lambda|\le3L/5\}.
\]
For each center \(\lambda\in D_L\), use the radial bump in (Z.13),
replace \(Ky_1\) by \(\lambda\cdot y\) and take the negative directional
derivative along \(\lambda/|\lambda|\) for the velocity. Write
\(h_\lambda\) for the normalized projected label of (Z.19), now using
the shell \(||\xi|-|\lambda||\le L^{1/2}\), and \(g_\lambda\) for
its physical image. All labels here depend on \(L\).

Rotations preserve the plateau and the data norms. In (Z.16) the
translated-peak errors tend to zero uniformly since \(K=|\lambda|\ge
2L/5\) and the discarded tails start at \(L^{1/2}\). The shells lie
in \(1/4\le r/L\le3/4\) for large \(L\). Thus (Z.8) gives
\(|B_L(r)|^2\ge e^{-9\pi/16}/2=:b_0\) throughout them. By (Z.15)
and the uniform cutoff estimate following (Z.19),
\(\|S_T^{-1}g_\lambda\|^2\ge 1+2b_0-o(1)\) uniformly. Hence (Z.6)
gives \(\|\beta_T^*g_\lambda\|^2\ge c_0>0\) for large \(L\).

On each shell the multiplier in (Z.14) is at most \(\sqrt{2r}\)
in modulus and the projected norm is bounded below by a constant
times \(\sqrt L\). Consequently, extending by zero off that shell,
\[
 |\widehat h_\lambda(\xi)|\le C\big(
 |H(\xi-\lambda)|+|H(\xi+\lambda)|\big).
\]
Since \(H\) is Schwartz, Young's convolution inequality yields
\(\int_{D_L}|\langle u,h_\lambda\rangle|^2\,d\lambda
\le C'\|u\|^2\), with \(C'\) independent of \(L\). The same bound
holds for \(g_\lambda\) by the common unitary in (Z.19). Applying
it to the images under \(\beta_T\) of an orthonormal basis and
summing by Tonelli gives
\[
 c_0|D_L|\le\int_{D_L}\|\beta_T^*g_\lambda\|^2\,d\lambda
 \le C'\|\beta_T\|_{\mathrm{HS}}^2 . \tag{Z.20}
\]
The volume is a positive constant times \(L^3=T^{3/4}\). This
argument uses a wider annulus than (Z.2) and gives no matching upper
bound.

\subsection{Finiteness and identification of the particle
number}\label{finiteness-and-identification-of-the-particle-number}

For each fixed \(T\), the massless spatial factor
\(B=\tfrac12|D_y|^{-1/2}\chi |D_y|^{-1/2}\) is bounded and compact. To
see this, split \(\chi^{1/2}|D_y|^{-1/2}\) at \(|\xi|=R\). The low part
is Hilbert--Schmidt by \(\chi^{1/2}\in L^2\) and
\(\int_{|\xi|\le R}|\xi|^{-1}d\xi<\infty\). The high part has norm at
most \(R^{-1/2}\). Take the product with its adjoint in the order giving
\(2B\).

In the free interaction picture on the doubled coordinates
\((z,\mathcal C z)\), with \(A_y=|D_y|\), the block generator of (Z.4)
is

\[
G_{\sigma\tau}(s)=-i\sigma\, T f(s)
     e^{i\sigma sA_y} B e^{-i\tau sA_y},\qquad \sigma,\tau=\pm1 .
\]

It is bounded and norm continuous at fixed \(T\). Let \(Y'=GY\) with
\(Y(-2)=I\). The primitive \(R(s)=\int_{-2}^s G_{+-}(v)\,dv\) has
Fourier kernel bounded in modulus by

\[
C_T\,\frac{|\widehat\chi(\xi-\zeta)|}
{\sqrt{|\xi||\zeta|}\,(|\xi|+|\zeta|)} .
\tag{Z.21}
\]

This follows by a single integration by parts with the upper boundary
included. The square is bounded by a constant times
\(|\widehat\chi(\xi-\zeta)|^2/(|\xi|^2|\zeta|^2)\). For \(k\ne0\),

\[
\int_{\mathbb R^3}\frac{d\xi}{|\xi|^2|\xi-k|^2}
 =\frac{C}{|k|}.
\]

Scaling and rotation give the formula. The two separate inverse-square
singularities and the fourth-power tail give a finite constant. The
remaining integral \(\int |\widehat\chi(k)|^2/|k|\,dk\) is finite also
at zero. This proves Hilbert--Schmidt continuity of \(R(s)\) by
domination, without an infrared cutoff.

Integrating the off-diagonal equation by parts gives

\[
Y_{+-}(s)=\int_{-2}^sG_{++}(v)Y_{+-}(v)\,dv
 {}+R(s)Y_{--}(s)-\int_{-2}^sR(v)Y_{--}'(v)\,dv .
\]

The last two terms are Hilbert--Schmidt. Iteration in that ideal and
uniqueness of the bounded solution show that the exact off-diagonal
block is Hilbert--Schmidt. Free endpoint rotations and the unitary
dilation preserve this property. These estimates establish finiteness
for each \(T\) and are not used for the large-\(T\) lower bound.

By the bosonic Shale criterion [3, Thm. A.2], choose the Fock implementer
\(\mathcal U_T\) with
\(\mathcal U_T\mathcal W(g)\mathcal U_T^*=\mathcal W(S_Tg)\) for
displacements \(\mathcal W(g)=\exp(a^\dagger(g)-a(g))\). The inverse
Weyl action differentiated in \(g,ig\) gives
\(\mathcal U_T^* a(g)\mathcal U_T\Omega=a^\dagger(\mathcal C\beta_T^*g)\Omega\).
Thus the mode occupation equals \(\|\beta_T^*g\|^2\) and summing over an
orthonormal basis gives the total mean \(\|\beta_T\|_{\mathrm{HS}}^2\).
This completes (Z.1).

\textbf{Scope.} The counterexample uses the allowed nonnegative class,
in which a smooth interior zero is permitted. It disproves a statement
for all profiles. It asserts neither that every massless profile causes
the same effect nor that (Z.1) is a sharp estimate for the total number.
All dilations, the shrinking physical momentum band and the conclusion
concern \(T\to\infty\) only.

\section{Scope and provenance}\label{scope-and-provenance}

The stated rates concern outgoing free data. They do not give uniform
rates at a fixed operation region, in intermediate states during the
switching, or for a mass closing with \(T\). There is no exponential claim
or detector implementation. The massive estimate controls every fixed
energy weight at each fixed positive mass. The massless example is an
existence result within the nonnegative class; no assertion is made for
every permitted pulse or about the sharp maximum of the total number.
The scalar Weber connection is a prior result {[}6{]}; here it is
converted into a lower bound for a bona fide normalized mode of the
compact spatial problem. Slow massive decay is not inferred merely from
adiabatic weak covariance convergence {[}1{]}, fixed-pulse
implementability {[}2{]}, or the off-diagonal Born term [3].

\section*{Declarations}
\textbf{Funding.} None. \textbf{Conflicts of interest.} None.

\textbf{Data availability.} This analytical study generated no datasets.

\textbf{AI assistance.} The author formulated the research questions and directed the research. The AI assistant carried out the research and drafted most of the manuscript under the author's direction. The author personally checked and understood some, but not all, parts of the work.
OpenAI Codex contributed to proof checking, drafting the integrated particle-number bound, and revising the manuscript.

\section*{References}
\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  N. Drago and C. Gérard,
  \href{https://arxiv.org/pdf/1609.03080}{\emph{On the adiabatic limit
  of Hadamard states}},
  \href{https://doi.org/10.1007/s11005-017-0947-x}{Lett. Math. Phys.
  \textbf{107}, 1409--1438 (2017)}. Eq. (3.8) and Theorems 3.4 and 4.4.
\item
  S. N. M. Ruijsenaars,
  \href{https://www.ilorentz.org/IL-publications/dissertations/sources/Ruijsenaars_1976.pdf}{\emph{Quantum
  Theory of Relativistic Charged Particles in External Fields}}, Leiden
  dissertation (1976), Ch. 2, §4.D, Theorem 4.4, Eqs. (4.66)--(4.71) and
  Corollary 4.5. The spin-zero analysis exhibits the energy sum in the
  integrated off-diagonal kernel and gives implementability for the
  specified external electric or scalar fields. Fixed-pulse
  implementability does not give the decay in (M.1).
\item
  J. Dereziński, \href{https://arxiv.org/pdf/1307.1162}{\emph{Quantum
  fields with classical perturbations}}, §2.3.4, Eqs.
  (2.104)--(2.107), and Appendix A, Theorem A.2. The neutral scalar
  mass-like coupling is the relevant model. The displayed repeated
  integrations by parts for scattering there use the Born kernel. The
  simultaneous derivative in §1.2 above applies at every Dyson order and
  permits summation in the energy-weighted Hilbert--Schmidt norm.
\item
  R. Dabrowski and G. V. Dunne,
  \href{https://arxiv.org/pdf/1606.00902}{\emph{On the Time Dependence
  of Adiabatic Particle Number}},
  \href{https://doi.org/10.1103/PhysRevD.94.065005}{Phys. Rev.~D
  \textbf{94}, 065005 (2016)}. Section II, especially Eqs. (1)--(2) and
  (11)--(14), describes temporal Klein--Gordon scattering for a
  spatially homogeneous electric background and distinguishes the final
  frequency decomposition from intermediate basis choices. Its separated
  modes do not supply the spatial trace estimate needed here.
\item
  C. Gérard and M. Wrochna,
  \href{https://arxiv.org/pdf/1609.00190}{\emph{Hadamard property of the
  in and out states for Klein-Gordon fields on asymptotically static
  spacetimes}}, Theorem 5.5, Eq. (5.9). The in/out projections differ
  from reference projections by smoothing remainders in their setting.
  Smoothing on a noncompact slice by itself gives neither spatial trace
  control nor a rate in the dilation parameter.
\item
  L. Kofman, A. Linde and A. A. Starobinsky,
  \href{https://arxiv.org/pdf/hep-ph/9704452}{\emph{Towards the Theory
  of Reheating After Inflation}},
  \href{https://doi.org/10.1103/PhysRevD.56.3258}{Phys. Rev.~D
  \textbf{56}, 3258 (1997)}, Eqs. (50), (54)--(55). The single parabolic
  passage gives the scalar coefficient used for comparison. The finite
  switching and compact spatial transfer are established above.
\item
  NIST Digital Library of Mathematical Functions,
  \href{https://dlmf.nist.gov/12.2}{§12.2, Weber equation and values at
  zero}, \href{https://dlmf.nist.gov/12.5\#E1}{§12.5, Eq. (12.5.1)}, and
  \href{https://dlmf.nist.gov/5.5\#E3}{§5.5, Eq. (5.5.3)}. These fix the
  special-function conventions in §2.2.1.
\item
  S. R. Das, D. A. Galante and R. C. Myers,
  \href{https://arxiv.org/abs/1602.08547}{\emph{Quantum Quenches in Free
  Field Theory: Universal Scaling at Any Rate}}, §3.2, Eq. (3.12).
\item
  C. J. Fewster and R. Verch,
  \href{https://arxiv.org/abs/1810.06512}{Quantum fields and local
  measurements}, relative scattering and its causal localization.
\end{enumerate}

\end{document}